\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\hypersetup{pdftitle={The Ptolemaic and CAT(0) edge sums of the line graph of the Petersen graph are 64/3},
  pdfauthor={Justin Bronder}}

\newif\ifdraftmarks \draftmarksfalse

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Lam}{\Lambda(P)}
\newcommand{\kP}{\kappa_{\mathrm P}}
\newcommand{\kC}{\kappa_{\mathrm{CAT}(0)}}
\newcommand{\km}{\kappa_{m}}
\newcommand{\Cq}{\mathcal C}
\newcommand{\R}{\mathbb R}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\dz}{d^{(0)}}
\newcommand{\dw}{d^{(1)}}

\title{The Ptolemaic and CAT(0) edge sums of the line graph\\ of the Petersen graph are $64/3$}
\author{Justin Bronder\thanks{Independent researcher. E-mail: \href{mailto:bronder@corabo.com}{bronder@corabo.com}. ORCID: \href{https://orcid.org/0009-0006-0452-8314}{0009-0006-0452-8314}. The use of AI in this work is described in Section~\ref{sec:contrib}.}}
\date{16 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $P$ be the Petersen graph and $\Lam$ its line graph. For a pseudometric $d$ on the
fifteen vertices of $\Lam$ let $\Cq(d)=4\max_\lambda\sum_{i<j}\lambda_i\lambda_j d_{ij}$, the
maximum over probability vectors. Tomar showed that the Ptolemaic relaxation
$\kP(\Lam)$, the supremum of $\sum_{ij\in E}d_{ij}/\Cq(d)$ over nonzero Ptolemaic
pseudometrics, lies strictly below $45/2$, observed that it is at least $64/3$, and called the
value $64/3$ plausible. Lepiarz narrowed the interval to $[64/3,\,439/20]$ and left the optimum
open. We prove
\[
\kC(\Lam)=\kP(\Lam)=\frac{64}{3},
\]
and we determine all optimal pseudometrics: up to scaling there are exactly $150$, forming two
orbits of sizes $120$ and $30$ under $\Aut(\Lam)\cong S_5$. Each is the pull-back of a
three-point configuration in the Euclidean plane, so a single bound over all Ptolemaic
pseudometrics forces every optimizer to collapse to a plane triangle. The upper bound is an
exact rational certificate on seven regions covering all feasible points up to symmetry. In the
two regions that contain an optimum, $64/3-\sum_E d$ is a nonnegative combination of valid
quadratic inequalities plus a positive definite quadratic form in the deviation from that
optimum. Positive definiteness gives the classification. Assuming five results from recent unrefereed preprints on the asymptotic spectrum, as in
Tomar's Theorem~C, it follows that the graph tensor of $\Lam$ has asymptotic rank $n^{64/3}$ over
every field. Under the same hypotheses the wire-price matrices of the maximizing spectral points are exactly
the $150$ optimal pseudometrics. The certificates were checked in exact
arithmetic by separate implementations using three different tests of positive definiteness.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{The question}
The Petersen graph $P$ is a cubic graph on ten vertices with no $3$-edge-colouring. Its line
graph $\Lam$ has $15$ vertices and $30$ edges, and the three edges at each vertex of $P$ form a
triangle of $\Lam$; these ten triangles partition $E(\Lam)$. We determine the largest possible
edge sum of a Ptolemaic, or CAT(0), pseudometric on $V(\Lam)$ under a natural normalization,
a question raised by Tomar~\cite{Tomar} and studied by Lepiarz~\cite{LepiarzPet}.

\subsection{Definitions}
Let $G=(V,E)$ be a finite graph. For a pseudometric $d$ on $V$ put
\begin{equation}\label{eq:C}
\Cq(d)\;=\;2\max_{\lambda}\sum_{u,v\in V}\lambda_u\lambda_v\,d(u,v)
\;=\;4\max_{\lambda}\sum_{\{u,v\}}\lambda_u\lambda_v\,d(u,v),
\end{equation}
the maximum over probability vectors $\lambda$ on $V$ (the first sum is over ordered pairs, the
second over unordered pairs). A pseudometric is \emph{Ptolemaic} if every four points
$a,b,c,\ell$ satisfy
\begin{equation}\label{eq:ptolemy}
d(a,b)\,d(c,\ell)\;\le\;d(a,c)\,d(b,\ell)+d(a,\ell)\,d(b,c)
\end{equation}
for each of their three pairings. Following Tomar~\cite[\S8]{Tomar}, let $\kC(G)$, $\kP(G)$
and $\km(G)$ be the suprema of the common ratio
\[
\frac{\sum_{uv\in E}d(u,v)}{\Cq(d)},\qquad d\ne0,
\]
over three classes of pseudometrics on $V$: those induced by configurations $V\to Y$ in CAT(0)
spaces $Y$; the Ptolemaic ones; and all pseudometrics. Tomar writes $\kappa$ for $\kC$, and
$\kP(G)$ is the Ptolemy--Zhou bound $B_{\mathrm{PZ}}$ of Wang, Cao, Li and Gao~\cite{WCLG}.
Configurations in CAT(0) spaces induce Ptolemaic pseudometrics, by the theorem of Foertsch,
Lytchak and Schroeder~\cite[Theorem~1.3]{FLS07} (see also~\cite{BFW09}), so
$\kC(G)\le\kP(G)\le\km(G)$.

Since $\Cq$ and the edge sum are homogeneous of degree one and $\Cq(d)\ge d(u,v)$ (take
$\lambda$ uniform on $\{u,v\}$), $\kP(G)$ is the maximum of
\[
F(d)=\sum_{uv\in E}d(u,v)
\]
over the compact set of Ptolemaic pseudometrics with $\Cq(d)\le1$~\cite[\S1]{LepiarzPet}.
Writing $J$ for the all-ones matrix and $D=(d(u,v))$, the condition $\Cq(d)\le1$ says exactly
that $J-2D$ is \emph{copositive}: $w^\top(J-2D)w\ge0$ for all $w\in\R^V_{\ge0}$.

For a cubic graph $X$ on $t$ vertices, uniform mass on a triangle of $\Lambda(X)$ shows that the
sum of $d$ on each triangle is at most $\frac94\Cq(d)$, so $\km(\Lambda(X))\le\frac94t$, with
equality throughout when $X$ is $3$-edge-colourable~\cite[\S8]{Tomar}. Lepiarz~\cite{LepiarzPet}
calls $\Delta(\Lambda(X))=\frac94t-\kP(\Lambda(X))$ the \emph{Ptolemaic gap}.

\subsection{What was known}
\begin{itemize}
\item Tomar~\cite[Proposition~8.22]{Tomar} proved $\kP(\Lam)<\frac{45}{2}=\km(\Lam)$. By
  exhaustive search over the $3^{15}$ maps $V(\Lam)\to\{1,2,3\}$ he found the three-class
  grouping value $L(\Lam)=64/3$, attained only at the permutations of the edge-count profile
  $(12,8,8)$, with next value $169/8$. With his lemma on tripod
  configurations~\cite[Lemma~8.5]{Tomar} this gives $\kC(\Lam)\ge64/3$. He reports that local
  searches found nothing above $64/3$ and calls $\kP(\Lam)=64/3$ plausible but unproved. He also
  proved a small explicit gap $45/2-\kP(\Lam)\ge1/20000$~\cite[\S8]{Tomar}.
\item Lepiarz increased the uniform gap to $5/32$~\cite{LepiarzUniform}, proved
  $\kP(\Lam)\le1241/56$~\cite{LepiarzV1}, and then proved
  \[
  \frac{64}{3}\;\le\;\kP(\Lam)\;\le\;\frac{439}{20}
  \]
  in Lean~4~\cite[Theorem~1 and \S5]{LepiarzPet}, with an explicit three-class witness
  from~\cite{LepiarzV1}. He states that the exact optimum remains open.
\end{itemize}

\subsection{Results}
\begin{theorem}\label{thm:main}
Let $P$ be the Petersen graph. Then
\[
\kC(\Lam)\;=\;\kP(\Lam)\;=\;\frac{64}{3}.
\]
More precisely, every Ptolemaic pseudometric $d$ on $V(\Lam)$ with $\Cq(d)\le1$ satisfies
$F(d)\le64/3$, and equality holds for exactly $150$ such pseudometrics. These form two disjoint
$\Aut(\Lam)$-orbits, of sizes $120$ and $30$, described in Section~\ref{sec:lower}. Every
one of them has $\Cq(d)=1$, takes only the values $0,\frac23,\frac89$, and is induced by a
configuration of three points in the Euclidean plane.
\end{theorem}

\begin{corollary}\label{cor:gap}
The Ptolemaic gap of the Petersen line graph is
$\Delta(\Lam)=\frac{45}{2}-\frac{64}{3}=\frac{7}{6}$.
\end{corollary}

\begin{corollary}\label{cor:class}
Up to positive scaling, the pseudometrics attaining $\kP(\Lam)$ are exactly the $150$
pseudometrics of Theorem~\ref{thm:main}, and the same is true for $\kC(\Lam)$. In particular every
optimal pseudometric identifies the fifteen vertices to three points.
\end{corollary}

Each of the $150$ optima is induced by six maps $V(\Lam)\to\{1,2,3\}$ with profile a permutation
of $(12,8,8)$, so all of them occur among the maps attaining $L(\Lam)$ in Tomar's search, though he
does not count or classify them, and Lepiarz's witness is the representative of the $120$-element
orbit used below. What is new is the matching upper bound, valid for every Ptolemaic pseudometric
on the fifteen vertices however many distinct points it has, and with it the classification.

\begin{remark}[Pseudometrics versus metrics]\label{rem:pseudo}
Every optimum has zero distances between distinct vertices, so over strict metrics $64/3$ is a
supremum that is not attained. It is still the supremum: perturb the fifteen labelled plane points
by distinct displacements tending to zero, so that they become pairwise distinct. The induced
Euclidean metrics converge to the given pseudometric, $\Cq$ is continuous as a maximum over the
compact simplex, and rescaling by $1/\Cq$ gives metrics with ratio tending to $64/3$.
\end{remark}

For a graph $G$ and $n\ge2$ let $T(G,n)=\bigotimes_{ab\in E}E_{ab}(n)$ be the graph tensor on
the party set $V$, where the wire $E_{ab}(n)$ is the $n\times n$ identity matrix shared by $a$ and
$b$, and let $\widetilde R_{\mathbb F}$ denote asymptotic rank over a field $\mathbb F$. By
Strassen's duality, as in~\cite[\S8.1]{Tomar}, $\widetilde R_{\mathbb F}(T(G,n))=n^{\tau(G)}$
for an exponent $\tau(G)$ independent of $n$, with no hypothesis needed.

\begin{corollary}[Conditional asymptotic rank]\label{cor:tensor}
Assume hypotheses \textup{(H1)}, \textup{(H3)}, \textup{(H5)}, \textup{(H6)} and \textup{(H13)}
of Tomar~\cite{Tomar}. Then, over every field $\mathbb F$ and for every integer $n\ge2$,
\[
\widetilde R_{\mathbb F}\bigl(T(\Lam,n)\bigr)\;=\;n^{64/3}.
\]
\end{corollary}
\begin{proof}
Tomar's Lemma~8.5 gives $L(\Lam)\le\kC(\Lam)$ unconditionally, so $L(\Lam)\le64/3$ by
Theorem~\ref{thm:main}; the value $L(\Lam)=64/3$, attained at the three-class partitions of
Section~\ref{sec:lower}, is~\cite[Proposition~8.22]{Tomar}. Under (H13), Proposition~8.2
of~\cite{Tomar} gives $\tau(\Lam)\ge L(\Lam)$, and under (H1), (H3), (H5) and (H6),
Proposition~8.4 of~\cite{Tomar} gives $\tau(\Lam)\le\kC(\Lam)$. Hence
\[
\frac{64}{3}\;=\;L(\Lam)\;\le\;\tau(\Lam)\;\le\;\kC(\Lam)\;=\;\frac{64}{3}. \qedhere
\]
\end{proof}
Hypotheses (H1), (H3), (H5) and (H6) are results of a recent OpenAI preprint on the Euclidean
geometry of the asymptotic spectrum of tensors, and (H13) is a theorem of its accompanying Lean
library, proved in prose only for square formats; none has yet been refereed. Tomar states his
own graph-tensor theorems under the same hypotheses. Over infinite fields (H3) can be dropped,
since there it enters only through Zhou's mass inequality~\cite[\S8]{Tomar}. The metric results
of this paper are unconditional.

\paragraph{Optimal wire prices.} Let $G=\Lambda(P)=(V,E)$. For a spectral point $\Phi$ on the parties $V$ over
a field $\mathbb F$, write $d_\Phi$ for its wire-price pseudometric, given by
$\Phi(E_{uv}(q))=q^{d_\Phi(u,v)}$ for $u\ne v$ and integers $q\ge2$.
By Strassen's duality \cite[eqs.~(2) and (18)]{Tomar},
\[
   \tau(G)=\max_\Phi \sum_{uv\in E} d_\Phi(u,v).
\]
We call a spectral point attaining this maximum \emph{maximizing}.

\begin{corollary}[Optimal wire prices]\label{cor:wire}
Fix a field and assume Tomar's hypotheses
\textup{(H1)}, \textup{(H3)}, \textup{(H5)}, \textup{(H6)} and \textup{(H13)}
\cite{Tomar}. As $\Phi$ ranges over the maximizing spectral
points on $V$, the full matrices $d_\Phi$ range over precisely the
$150$ labelled pseudometrics of Theorem~1.1.
\end{corollary}

\begin{proof}
Let $\Phi$ be maximizing. By Tomar's Theorem~8.3 and the proof of his
Proposition~8.4 \cite{Tomar}, $d_\Phi$ satisfies $\mathcal C(d_\Phi)\le1$
and comes from a configuration in a CAT(0) space. It is therefore Ptolemaic
\cite[Theorem~1.3]{FLS07}. By Corollary~1.5 its edge sum is $64/3$.
The equality statement in Theorem~1.1 applies to $d_\Phi$ itself.

For the converse, fix one of the $150$ matrices. Label its zero-distance
classes $A,B,C$ by their respective sizes $6,4,5$. The numbers of edges
between classes, in the order $AB,AC,BC$, are $w=(8,12,8)$.

First we determine the possible prices on three parties.
For $x\in\mathbb Z_{>0}^3$ put
\[
 T_x=E_{AB}(2^{x_1})\boxtimes E_{AC}(2^{x_2})\boxtimes E_{BC}(2^{x_3}),
\]
where $\boxtimes$ groups the legs of each party. By the full rectangular
formula \textup{(H13)} and duality,
\[
  \log_2\widetilde{\mathrm R}(T_x)=\omega(x)=\max_\varphi p(\varphi)\cdot x,
\]
where $p(\varphi)$ lists the three wire prices in the same order.
Fix any $\varphi$ attaining the maximum at $w$. Clearing denominators
and using homogeneity gives $p(\varphi)\cdot x\le\omega(x)$ for all
$x\in\mathbb Q_{>0}^3$, with equality at $w$. Since $(12+8)\cdot8>12\cdot8$,
Tomar's Definition~8.1 gives, throughout a neighbourhood of $w$,
\[
 \omega(x)=\frac{(x_1x_2+x_1x_3+x_2x_3)^2}{4x_1x_2x_3},
 \qquad
 \omega(w)=\frac{64}{3}.
\]
Thus $\omega(x)-p(\varphi)\cdot x$ has a local minimum at $w$ by continuity.
Differentiation gives
\[
 p(\varphi)=\nabla\omega(w)=(2/3,\,8/9,\,2/3).
\]
Let $\pi\colon V\to\{A,B,C\}$ send each vertex to its class. By
\cite[Lemma~C.33]{Tomar}, $\Phi=\varphi\circ\operatorname{gr}_\pi$ is a spectral point
with zero prices within classes and the displayed prices between them.
This is the prescribed matrix. Its edge sum is $64/3$, so $\Phi$ is
maximizing by Corollary~1.5.
\end{proof}

The realization of these $150$ matrices uses only the full \textup{(H13)}
among the five hypotheses, over any field. For the three-party pullback
construction see also \cite[proof of Theorem~4]{WCLG}.

\begin{remark}[A second derivation of the prices]\label{rem:stationarity}
The three-party prices can also be found without the full formula for $\omega$. Let $\varphi$ be
a three-party spectral point with $8p_{AB}+12p_{AC}+8p_{BC}=64/3$; it exists under the lower
bound in (H13) alone. Write $P$ for the symmetric $3\times3$ matrix of its prices, with zero
diagonal, and $f(\lambda)=2\lambda^\top P\lambda$ on the simplex. By~\cite[Theorem~8.3]{Tomar},
which uses (H3) over finite fields, $f\le1$. At the interior point
$\lambda^*=(\frac38,\frac14,\frac38)$, $f(\lambda^*)=\frac3{64}(8p_{AB}+12p_{AC}+8p_{BC})=1$, so
$\lambda^*$ is an interior maximum and $P\lambda^*=\frac12\mathbf 1$. This invertible linear system
has the unique solution $(p_{AB},p_{AC},p_{BC})=(\frac23,\frac89,\frac23)$. Neither derivation
uses Theorem~\ref{thm:main}, which enters Corollary~\ref{cor:wire} only through the forward
direction and through Corollary~\ref{cor:tensor}.
\end{remark}

\subsection{Method}
The proof is computer-assisted; the certificate and its verification are exact.
\begin{enumerate}
\item \emph{Lower bound} (Section~\ref{sec:lower}). Three points in the plane give pseudometrics
  with $\Cq=1$ and $F=64/3$.
\item \emph{Symmetry reduction} (Section~\ref{sec:sym}). $\Aut(\Lam)$ permutes the six perfect
  matchings of $P$ sharply $3$-transitively, so we may order three of the six matching sums.
  Seven boxes in two coordinates then cover all feasible points up to symmetry.
\item \emph{Valid inequalities} (Section~\ref{sec:ineq}). A finite list of quadratic polynomials
  in $d$ that are nonnegative on the feasible set of each box: products of valid linear forms,
  Ptolemy slacks, and three families derived from copositivity, among them the \emph{split
  inequality}.
\item \emph{Exact certificates} (Section~\ref{sec:upper}). In the two boxes that contain an
  optimum $d_0$, $64/3-F$ is an exact nonnegative combination of valid inequalities plus a
  positive definite quadratic form in $d-d_0$. In the five other boxes a similar identity shows
  $F<64/3$.
\item \emph{Rigidity} (Section~\ref{sec:rigid}). Positive definiteness forces equality only at
  $d_0$, which with the symmetry reduction yields exactly the two orbits.
\end{enumerate}

\section{Notation and symmetry}\label{sec:sym}

\subsection{Labelling}
We use the labelling of Lepiarz~\cite[\S5]{LepiarzPet}. The vertices of $P$ are $i$ (outer) and
$5+i$ (inner), $i\in\mathbb Z/5$, and its edges are numbered
\[
3i\;=\;\{i,i+1\},\qquad 3i+1\;=\;\{5+i,\,5+(i+2)\},\qquad 3i+2\;=\;\{i,\,5+i\},
\]
with ring indices reduced modulo five before the offset is added. These fifteen edges are the
vertices of $\Lam$, two being adjacent when they meet in $P$. A pseudometric $d$ is a point of
$\R^{105}$, with coordinates $d_{ab}$, $a<b$, in lexicographic order.

\subsection{Perfect matchings and the symmetry group}
The Petersen graph has exactly six perfect matchings $M_0,\dots,M_5$, which we number in
lexicographic order of their sorted edge lists; they are exactly the independent sets of size five
in $\Lam$. Every edge of $P$ lies in exactly two of them, and distinct edges lie in distinct pairs,
so $\Aut(\Lam)$ acts faithfully on $\{M_0,\dots,M_5\}$. Identifying $P$ with the graph of disjoint
two-subsets of a five-element set, the $120$ permutations of the five elements act faithfully on
$\Lam$; an exhaustive enumeration confirms that there are no other automorphisms, so
$\Aut(\Lam)\cong\Aut(P)\cong S_5$. This group acts sharply $3$-transitively on the six matchings.

For a pseudometric $d$ put
\[
S_j(d)\;=\;\sum_{\{a,b\}\subset M_j}d_{ab}\qquad(0\le j\le5).
\]
Uniform mass on the five vertices of $M_j$ gives $S_j\le25/4$ whenever $\Cq(d)\le1$. Since
$F$, $\Cq$ and the Ptolemy property are $\Aut(\Lam)$-invariant and the action on matchings is
$3$-transitive, every feasible $d$ has at least one image under $\Aut(\Lam)$ with
\begin{equation}\label{eq:order}
0\;\le\;S_3\;\le\;S_1\;\le\;S_5\;\le\;\min(S_0,S_2,S_4)\;\le\;\frac{25}{4}
\end{equation}
(several, in case of ties). Call such $d$ \emph{ordered}. The subgroup fixing $M_3$ has order $20$.

\subsection{Seven boxes}
The following seven closed boxes cover the triangle $\{0\le S_3\le S_1\le 25/4\}$, as one sees
from the two successive interval partitions; the lower bounds on $S_1$ in Boxes 4--6 use
$S_1\ge S_3$.
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}cll@{}}
\toprule
Box & $S_3$ & $S_1$\\
\midrule
0 & $[0,\frac12]$ & $[0,\frac{11}4]$\\
1 & $[0,\frac12]$ & $[\frac{11}4,\frac{17}4]$\\
2 & $[0,\frac12]$ & $[\frac{17}4,\frac{25}4]$\\
3 & $[\frac12,\frac54]$ & $[0,\frac{25}4]$\\
4 & $[\frac54,\frac94]$ & $[\frac54,\frac{25}4]$\\
5 & $[\frac94,\frac72]$ & $[\frac94,\frac{25}4]$\\
6 & $[\frac72,\frac{25}4]$ & $[\frac72,\frac{25}4]$\\
\bottomrule
\end{tabular}
\end{center}

\section{The lower bound and the two orbits}\label{sec:lower}

Choose a perfect matching $C$ of $P$ and a $4$-edge matching $B$ of $P$ edge-disjoint from $C$,
and let $A$ be the remaining six edges. Map the classes $A,B,C$ to the points
\[
a=\left(-\tfrac49,0\right),\qquad b=\left(0,\tfrac{2\sqrt5}9\right),\qquad c=\left(\tfrac49,0\right)
\]
of the Euclidean plane, and let $d$ be the induced pseudometric:
\[
d=0\ \text{within a class},\qquad d_{AB}=d_{BC}=\tfrac23,\qquad d_{AC}=\tfrac89 .
\]
(Indeed $|ab|^2=\frac{16}{81}+\frac{20}{81}=\frac{36}{81}$ and $|ac|=\frac89$.) The plane is
CAT(0), so $d$ is admissible for $\kC$ and hence, by~\cite{FLS07}, Ptolemaic. (Ptolemy's
inequality also follows directly, since any four vertices include two in the same class.) The
classes have the distinct sizes $6,4,5$, so the distance matrix determines the partition.

\begin{lemma}\label{lem:witness}
Each such $d$ has $\Cq(d)=1$ and $F(d)=64/3$.
\end{lemma}
\begin{proof}
For class masses $\alpha,\beta,\gamma\ge0$ (on $A,B,C$),
\[
9\,w^\top(J-2D)w\;=\;(3\beta-\alpha-\gamma)^2+8(\alpha-\gamma)^2\;\ge\;0,
\]
an identity of quadratic forms in the fifteen weights; this is Lepiarz's
decomposition~\cite[\S5]{LepiarzPet}. So $\Cq(d)\le1$, with equality at masses $3:2:3$. Of the
$30$ edges of $\Lam$, $8$ join $A$ to $B$, $12$ join $A$ to $C$, $8$ join $B$ to $C$, and $2$ lie
inside $A$: the eight vertices of $P$ covered by $B$ each see one edge of each class, and the two
uncovered vertices each see two edges of $A$ and one of $C$. Hence
$F=16\cdot\frac23+12\cdot\frac89=\frac{64}3$.
\end{proof}

The complement of $C$ in $P$ is two disjoint $5$-cycles, so $B$ consists of two edges from each,
giving $25$ choices for each $C$, and $150$ pseudometrics in all. The two vertices of $P$ missed
by $B$ lie one on each $5$-cycle; in $5$ of the $25$ cases they are joined by an edge of $C$.
See Figure~\ref{fig:cycles}.

\begin{figure}[ht]
\centering
\begin{tabular}{c@{\qquad}c}
\begin{tikzpicture}[scale=1.05,v/.style={circle,draw,fill=white,inner sep=1.2pt,font=\scriptsize},m/.style={circle,draw=red!70!black,very thick,fill=red!10,inner sep=1.2pt,font=\scriptsize}]
\draw[gray,dashed] (0.000,1.000)--(3.951,-0.309);
\draw[gray,dashed] (0.951,0.309)--(2.412,0.809);
\draw[gray,dashed] (0.588,-0.809)--(3.000,-1.000);
\draw[gray,dashed] (3.588,0.809)--(-0.588,-0.809);
\draw[gray,dashed] (2.049,-0.309)--(-0.951,0.309);
\draw[black] (3.951,-0.309)--(3.588,0.809);
\draw[black] (0.951,0.309)--(0.588,-0.809);
\draw[black] (2.412,0.809)--(2.049,-0.309);
\draw[black] (2.049,-0.309)--(3.000,-1.000);
\draw[black] (-0.951,0.309)--(0.000,1.000);
\draw[black] (-0.951,0.309)--(-0.588,-0.809);
\draw[blue!70!black,line width=2.2pt] (0.000,1.000)--(0.951,0.309);
\draw[blue!70!black,line width=2.2pt] (2.412,0.809)--(3.588,0.809);
\draw[blue!70!black,line width=2.2pt] (3.000,-1.000)--(3.951,-0.309);
\draw[blue!70!black,line width=2.2pt] (-0.588,-0.809)--(0.588,-0.809);
\node[v] at (0.000,1.000) {0};
\node[v] at (0.951,0.309) {1};
\node[v] at (2.412,0.809) {2};
\node[m] at (2.049,-0.309) {3};
\node[m] at (-0.951,0.309) {4};
\node[v] at (3.951,-0.309) {5};
\node[v] at (0.588,-0.809) {6};
\node[v] at (3.588,0.809) {7};
\node[v] at (3.000,-1.000) {8};
\node[v] at (-0.588,-0.809) {9};
\end{tikzpicture}
&
\begin{tikzpicture}[scale=1.05,v/.style={circle,draw,fill=white,inner sep=1.2pt,font=\scriptsize},m/.style={circle,draw=red!70!black,very thick,fill=red!10,inner sep=1.2pt,font=\scriptsize}]
\draw[gray,dashed] (0.000,1.000)--(3.951,-0.309);
\draw[gray,dashed] (0.951,0.309)--(2.412,0.809);
\draw[gray,dashed] (0.588,-0.809)--(3.000,-1.000);
\draw[gray,dashed] (3.588,0.809)--(-0.588,-0.809);
\draw[gray,dashed] (2.049,-0.309)--(-0.951,0.309);
\draw[black] (0.000,1.000)--(0.951,0.309);
\draw[black] (2.412,0.809)--(3.588,0.809);
\draw[black] (3.000,-1.000)--(3.951,-0.309);
\draw[black] (2.049,-0.309)--(3.000,-1.000);
\draw[black] (-0.588,-0.809)--(0.588,-0.809);
\draw[black] (-0.951,0.309)--(-0.588,-0.809);
\draw[blue!70!black,line width=2.2pt] (3.951,-0.309)--(3.588,0.809);
\draw[blue!70!black,line width=2.2pt] (0.951,0.309)--(0.588,-0.809);
\draw[blue!70!black,line width=2.2pt] (2.412,0.809)--(2.049,-0.309);
\draw[blue!70!black,line width=2.2pt] (-0.951,0.309)--(0.000,1.000);
\node[v] at (0.000,1.000) {0};
\node[v] at (0.951,0.309) {1};
\node[v] at (2.412,0.809) {2};
\node[v] at (2.049,-0.309) {3};
\node[v] at (-0.951,0.309) {4};
\node[v] at (3.951,-0.309) {5};
\node[v] at (0.588,-0.809) {6};
\node[v] at (3.588,0.809) {7};
\node[m] at (3.000,-1.000) {8};
\node[m] at (-0.588,-0.809) {9};
\end{tikzpicture}
\\[2pt]
\small (a) $\dz$, orbit of size $30$ & \small (b) $\dw$, orbit of size $120$
\end{tabular}
\caption{The two ordered representatives, with $C=M_3$ (dashed). Removing $C$ leaves the two
$5$-cycles $(0,1,6,9,4)$ and $(2,3,8,5,7)$ of $P$, drawn as pentagons. Thick edges form $B$, thin
solid edges form $A$, and circled vertices are the two vertices of $P$ missed by $B$. In (a) the
missed vertices $3,4$ are joined by an edge of $C$, which gives the $30$-element orbit; in (b) the
missed vertices $8,9$ are not, which gives the $120$-element orbit. Panel (b) is Lepiarz's
witness.}
\label{fig:cycles}
\end{figure}
Computation with the full group gives:

\begin{proposition}\label{prop:orbits}
The $150$ pseudometrics form exactly two $\Aut(\Lam)$-orbits: an orbit of size $30$
(stabilizer of order $4$), in which the two vertices missed by $B$ are joined by an edge of $C$,
and an orbit of size $120$ (trivial stabilizer), in which they are not. Each orbit has exactly
one ordered representative, namely $C=M_3=\{2,3,4,7,9\}$ and
\begin{center}
\renewcommand{\arraystretch}{1.3}
\begin{tabular}{@{}lllll@{}}
\toprule
Representative & $B$ & sorted $(S_j)$ & Box & Orbit size\\
\midrule
$\dz$ & $\{0,8,10,13\}$ & $(0,\frac83,\frac{16}3,\frac{16}3,\frac{16}3,\frac{16}3)$ & 0 & 30\\
$\dw$ & $\{1,5,6,12\}$ & $(0,\frac{32}9,\frac{44}9,\frac{16}3,\frac{52}9,\frac{52}9)$ & 1 & 120\\
\bottomrule
\end{tabular}
\end{center}
Here $S_3=0$ in both cases, $S_1(\dz)=8/3$ and $S_1(\dw)=32/9$, and
$\frac83<\frac{11}4<\frac{32}9<\frac{17}4$.
\end{proposition}

Lepiarz's witness, $A=\{0,8,10,11,13,14\}$, $B=\{1,5,6,12\}$, $C=\{2,3,4,7,9\}$, is $\dw$.

\section{Valid inequalities}\label{sec:ineq}

Throughout, $M=J-2D$ and $q(w)=w^\top Mw$ for $w\in\R^{15}$; thus
$q(w)=(\sum_iw_i)^2-4\sum_{i<j}w_iw_jd_{ij}$ is affine-linear in $d$ for fixed $w$, and
$\Cq(d)\le1$ means $q(w)\ge0$ for all $w\ge0$. All polynomials below are in the $105$ coordinates
$d_{ab}$ and have degree at most two. Each is nonnegative on the set of Ptolemaic pseudometrics
with $\Cq\le1$ lying in the box under consideration.

\subsection{Linear forms and their products}
The valid linear forms are: the constant $1$; $d_{ij}$; triangle slacks
$d_{ij}+d_{jk}-d_{ik}$; $1-d_{ij}$ and $\frac94-d_{ij}-d_{ik}-d_{jk}$ (uniform mass on two or
three points); $q(w)/(\sum w)^2$ for nonnegative integer $w\ne0$; the differences $S_i-S_j$
implied by the ordering~\eqref{eq:order}; the box bounds on $S_3$ and $S_1$; and $u-d_{ij}$ for
a pair inside $M_3$ when $u$ is at least the upper bound for $S_3$ (since $d_{ij}\le S_3$). A
product of two valid linear forms is a valid quadratic.

\subsection{Ptolemy slacks}
For four distinct vertices, twice each of the three slacks in~\eqref{eq:ptolemy} is a valid
quadratic.

\subsection{The split inequality}
\begin{lemma}\label{lem:split}
Let $M$ be a symmetric copositive matrix and let $r,s\ge0$ be vectors. Put $x=r^\top Mr$,
$y=s^\top Ms$ and $q_0=(r+s)^\top M(r+s)$. Then
\[
Q\;=\;2(x+y)\,q_0-(x-y)^2\;\ge\;0 .
\]
\end{lemma}
\begin{proof}
By copositivity $x,y\ge0$. Let $m=r^\top Ms$. We claim $m\ge-\sqrt{xy}$. This is clear if $m\ge0$.
If $m<0$, then $x+2tm+t^2y=(r+ts)^\top M(r+ts)\ge0$ for all $t\ge0$; this forces $y>0$, and
taking $t=-m/y>0$ gives $m^2\le xy$. Hence
$q_0=x+y+2m\ge(\sqrt x-\sqrt y)^2$, and
\[
Q\;=\;2(x+y)\bigl(q_0-(\sqrt x-\sqrt y)^2\bigr)+(\sqrt x-\sqrt y)^4\;\ge\;0. \qedhere
\]
\end{proof}
The supports of $r$ and $s$ may overlap. Applied to $M=J-2D$ with fixed nonnegative $r,s$
(the \emph{children} of the split $r+s$), the quantities $x,y,q_0$ are affine in $d$, so $Q$ is a
quadratic polynomial in $d$, valid whenever $\Cq(d)\le1$. In the data, $r,s$ are integer vectors
and a stored row evaluates Lemma~\ref{lem:split} on $r/W$ and $s/W$ with
$W=\sum_i(r_i+s_i)$; equivalently, the raw polynomial is divided by $W^4$.

\paragraph{The split family as one quadratic problem.}
The author proposed treating the whole family of split inequalities at once. Write
\[
\mu=r+s,\qquad h=r-s,\qquad\text{so}\qquad r=\tfrac12(\mu+h),\quad s=\tfrac12(\mu-h),
\]
and the condition $r,s\ge0$ becomes $|h_i|\le\mu_i$. With $q=\mu^\top M\mu$ one has $q_0=q$,
$x-y=h^\top M\mu$ and $2(x+y)=q+h^\top Mh$. Hence
\begin{equation}\label{eq:Kform}
Q\;=\;q^2+h^\top K_\mu(d)\,h,\qquad K_\mu(d)\;=\;qM-M\mu\mu^\top M .
\end{equation}
For fixed $\mu$, \eqref{eq:Kform} is a quadratic polynomial in $h$ with constant term $q^2$,
whose coefficients are quadratic in $d$. Moreover $K_\mu(d)\mu=q\,M\mu-M\mu\,q=0$ for every $d$,
whether or not $d$ is feasible.

This explains why split rows can be tight at the optima. Let $d_0\in\{\dz,\dw\}$ and let
$\mathbf x,\mathbf y\in\R^{15}$ be the class-constant lifts of $(-1,3,-1)$ and $(1,0,-1)$ on the
classes $(A,B,C)$ of $d_0$. Lemma~\ref{lem:witness} says $9M(d_0)=\mathbf x\mathbf x^\top+8\,\mathbf y\mathbf y^\top$.
If $\mu$ has class masses in ratio $3:2:3$, then $\mathbf x^\top\mu=\mathbf y^\top\mu=0$, so
$M(d_0)\mu=0$. Hence $q=0$, $K_\mu(d_0)=0$, and $Q(d_0)=0$ for every admissible $h$. Perturbing
$M=M(d_0)+\varepsilon N$ and writing $a=\mu^\top N\mu$, \eqref{eq:Kform} gives the exact expansion
\[
Q\;=\;\varepsilon\,a\,h^\top M(d_0)h+\varepsilon^2\bigl[a^2+a\,h^\top Nh-(h^\top N\mu)^2\bigr],
\]
with no higher-order terms. The first-order term sees $h$ only through $M(d_0)$, which has rank
$2$, while splits with $h\in\ker M(d_0)$ act only at second order.

\paragraph{Use in the search.}
With $z=(1,d)^\top$, let $\mathcal L_Y$ be the linear functional on polynomials of degree at most
two given by $\mathcal L_Y[z_iz_j]=Y_{ij}$, where $Y$ is a moment matrix of a degree-two
relaxation and $Y_{00}=1$. For a fixed $\mu$ put $c_\mu=\mathcal L_Y[q^2]$ and
$A_\mu=\mathcal L_Y[K_\mu]$, entrywise. We used~\eqref{eq:Kform} to search for $h$ with
$|h_i|\le\mu_i$ and $c_\mu+h^\top A_\mu h<0$. Such an $h$ supplies a violated split inequality.
We tested whole-class splits of balanced measures and explored additional directions by
numerical optimization. No global minimum of this auxiliary problem is needed for verification,
and the search plays no role in the proof, which uses only the final rows.

\subsection{Further copositivity inequalities}
\begin{lemma}\label{lem:pair}
Let $(a,b)$ and $(c,\ell)$ be pairs of vertices, $x=1-d_{ab}$, $y=1-d_{c\ell}$ and
$u=1-\frac12(d_{ac}+d_{a\ell}+d_{bc}+d_{b\ell})$. Then $xy-u^2\ge0$ whenever $d$ is a pseudometric
with $\Cq(d)\le1$.
\end{lemma}
\begin{proof}
With $r=e_a+e_b$ and $s=e_c+e_\ell$ we have $q(r)=4x$, $q(s)=4y$ and $r^\top Ms=4u$. If $u<0$, the
argument in the proof of Lemma~\ref{lem:split} gives $u^2\le xy$. If $u\ge0$, the triangle
inequalities $2d_{ab}\le d_{ac}+d_{bc}+d_{a\ell}+d_{b\ell}$ and its analogue for $c\ell$ give
$u\le\min(x,y)$, so $u^2\le xy$. The same holds for overlapping pairs, where the term $d_{jj}=0$
is omitted, and $xy-u^2=0$ for identical pairs.
\end{proof}

The next two inequalities are due to Lepiarz~\cite[\S6]{LepiarzPet}.
\begin{lemma}\label{lem:lep}
For distinct $i,j,k$ put $x=d_{ik}$, $y=d_{jk}$, $z=d_{ij}$. If $d$ is a pseudometric with
$\Cq(d)\le1$, then
\[
9z-4z(x+y+z)-(x-y)^2\;\ge\;0\qquad\text{and}\qquad 2(x+y)-z-(x+y)^2\;\ge\;0.
\]
\end{lemma}
\begin{proof}
For the first, if $z=0$ the triangle inequality forces $x=y$. Otherwise take weights
$(1+t,1-t,1)$ at $(i,j,k)$ with $t=(x-y)/(2z)$; the triangle inequality gives $|t|\le\frac12$, so
the weights are nonnegative, and $q=9-4(x+y+z)-(x-y)^2/z\ge0$. Multiply by $z$. For the second,
if $s=x+y\ge1$ take weights $(1,1,2s-2)$, which gives $q=4(2s-z-s^2)\ge0$. If $s\le1$ then
$2s-s^2-z\ge s-z\ge0$.
\end{proof}

\subsection{Symmetrized rows}
Some rows are averages of a base row over the $20$ automorphisms fixing $M_3$. In such a row only
hypotheses preserved by that subgroup are allowed: the symmetric classes above, the bounds on
$S_3$, pairs inside $M_3$, and the differences $S_i-S_3$ (which are permuted among themselves).
Bounds on $S_1$ are not allowed inside an averaged row.

\section{The upper bound}\label{sec:upper}

For each box we have rational weights $w_i\ge0$ and valid quadratics $Q_i$ from
Section~\ref{sec:ineq}. Write $z=(1,d)^\top\in\R^{106}$.

\subsection{The two boxes with an optimum}
\begin{proposition}\label{prop:box01}
Let $d_0=\dz$ for Box~0 and $d_0=\dw$ for Box~1. For that box there are rational weights
$w_i>0$ and a rational symmetric $105\times105$ matrix $A\succ0$ such that, identically in $d$,
\begin{equation}\label{eq:identity}
\frac{64}3-F(d)\;=\;\sum_iw_iQ_i(d)+(d-d_0)^\top A\,(d-d_0).
\end{equation}
Moreover $Q_i(d_0)=0$ for every $i$.
\end{proposition}
\begin{proof}[How the identity is verified]
Set $R(d)=64/3-F(d)-\sum_iw_iQ_i(d)$ and write $R(d)=z^\top Hz$ with $H$ symmetric. Let
$z_0=(1,d_0)^\top$. We verify $Hz_0=0$ and $H_{dd}\succ0$, where $H_{dd}$ is obtained by deleting
the constant row and column. Since $z-z_0=(0,d-d_0)^\top$, we have
\[
R(d)=(z-z_0)^\top H(z-z_0)=(d-d_0)^\top H_{dd}(d-d_0).
\]
This proves~\eqref{eq:identity} with $A=H_{dd}$. Of the $5{,}671$ coefficient slots of $R$,
$5{,}565$ determine the quadratic part; the remaining $105$ linear slots and the constant must
agree, and they do exactly.
\end{proof}
The data are summarized below. Rows are counted by outermost type, among rows of positive
weight; an averaged row is counted only under \texttt{sym}, and inside the averaged rows the base
rows are $62$ products and $8$ Ptolemy slacks (Box~0) and $49$ products and $9$ Ptolemy slacks
(Box~1). Types: \texttt{rlt} products of linear forms, \texttt{split} Lemma~\ref{lem:split},
\texttt{ptol} Ptolemy slacks, \texttt{sym} averaged rows, \texttt{pair} Lemma~\ref{lem:pair},
\texttt{lep} Lemma~\ref{lem:lep}.
\begin{center}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Certificate & rows & \texttt{rlt} & \texttt{split} & \texttt{ptol} & \texttt{sym} & \texttt{pair} & \texttt{lep}\\
\midrule
Box 0 ($\dz$) & 2{,}367 & 1{,}895 & 165 & 186 & 70 & 22 & 29\\
Box 1 ($\dw$) & 4{,}404 & 3{,}648 & 447 & 244 & 58 & 7 & 0\\
Box 1, alternative & 4{,}397 & 3{,}648 & 440 & 244 & 58 & 7 & 0\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{How the multipliers were found.}
We found candidate multipliers by solving a sequence of semidefinite programs with a growing
family of inequalities. Starting from rationalized multipliers in the two equality boxes, we set
$U=64/3$ and $\eta=0$ (in the notation of Proposition~\ref{prop:box26}) and removed all rows
positive at the corresponding witness. Pivoted QR selected $103$ multipliers and $103$
stationarity equations in each box. Exact rational elimination corrected the selected weights. We
then checked positivity of every retained weight, all equations of $Hz_0=0$, and positive
definiteness of $H_{dd}$ in exact arithmetic. The discovery process used floating point; exactness
describes the certificate and its verification. The selection of $103$ equations is a
computational choice, and no numerical rank assertion is needed.

\subsection{The five boxes without an optimum}
\begin{proposition}\label{prop:box26}
For Boxes $2$--$6$ there are rationals $U<64/3$ and $\eta\ge0$, rational weights $w_i\ge0$ and
valid quadratics $Q_i$ such that
\[
R(d)\;=\;U-F(d)-\sum_iw_iQ_i(d)-\eta\Bigl(105-\sum_{a<b}d_{ab}^2\Bigr)
\]
is a positive definite quadratic form in $z=(1,d)$. Hence $F<U<64/3$ on the box.
\end{proposition}
Since $0\le d_{ab}\le1$ on the feasible set, the bracket is nonnegative. The values are:
\begin{center}
\begin{tabular}{@{}crrc@{}}
\toprule
Box & $10^{10}\,U$ & $10^{10}\,\eta$ & $\frac{64}3-U$ (truncated)\\
\midrule
2 & $213{,}220{,}334{,}307$ & $55$ & $0.01129$\\
3 & $212{,}892{,}137{,}826$ & $58$ & $0.04411$\\
4 & $213{,}101{,}636{,}012$ & $54$ & $0.02316$\\
5 & $213{,}288{,}203{,}011$ & $54$ & $0.00451$\\
6 & $213{,}299{,}953{,}431$ & $56$ & $0.00333$\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Proof of the upper bound}
Let $d$ be a Ptolemaic pseudometric with $\Cq(d)\le1$. Replacing $d$ by an automorphic image,
we may assume that $d$ is ordered, so it lies in one of the seven boxes. In Boxes $2$--$6$,
$F(d)<64/3$ by Proposition~\ref{prop:box26}. In Boxes $0$ and $1$, every term on the right of
\eqref{eq:identity} is nonnegative, so $F(d)\le64/3$. Together with Lemma~\ref{lem:witness} this
proves $\kP(\Lam)=64/3$. The witnesses are induced by planar configurations, so
$\kC(\Lam)\ge64/3$, and $\kC\le\kP$ gives $\kC(\Lam)=64/3$. \qed

\section{Rigidity and the classification}\label{sec:rigid}
\begin{proof}[Proof of the classification in Theorem~\ref{thm:main}]
Let $d$ be a Ptolemaic pseudometric with $\Cq(d)\le1$ and $F(d)=64/3$, and let $g\in\Aut(\Lam)$
make $g\cdot d$ ordered. Then $g\cdot d$ lies in a closed box. It cannot lie in Boxes $2$--$6$, by
Proposition~\ref{prop:box26}. If it lies in Box $0$ or Box $1$, then by~\eqref{eq:identity}
the quadratic form $(g\cdot d-d_0)^\top A(g\cdot d-d_0)$ vanishes, and as $A\succ0$,
$g\cdot d=d_0$ for the representative $d_0$ of that box. Hence $d$ lies in the orbit of $\dz$ or
of $\dw$. Conversely every element of these orbits is optimal by invariance and
Lemma~\ref{lem:witness}. By Proposition~\ref{prop:orbits} there are $30+120=150$ of them.
\end{proof}
No further normalization is involved: the scale is fixed by $\Cq\le1$ (every optimum has
$\Cq=1$), and the ordering~\eqref{eq:order} is handled by the symmetry reduction. Since every
optimum is induced by a planar configuration, the optimal pseudometrics for $\kC$ are the same
$150$.

\section{Remarks on the certificate}\label{sec:remarks}

\paragraph{Whole-class splits in Box 1.}
In Box~1 a certificate exists in which each split separates a whole class of $\dw$ from the
other two; the weights may vary within each class. This alternative certificate has $440$ such
split rows, $220$ of type $AB\mid C$ and $220$ of type $A\mid BC$, alongside products and other
valid inequalities, and the same positive definiteness at $\dw$. The main Box~1 certificate
contains in addition seven split rows, three in kernel directions and four mixed, which were
added explicitly as starting rows during the search.

\paragraph{Box 0.}
Box~0 reuses split inequalities generated for Box~1: all $165$ of its split rows occur in the
Box~1 pool, $158$ from the whole-class list and the seven additional ones. Relative to the Box~0
partition, $98$ of the $165$ separate whole classes. We make no assertion that these $98$ alone
suffice.

\paragraph{The unrestricted pseudometric bound.}
The value $45/2$ in Corollary~\ref{cor:gap} is $\frac94\cdot10$, the triangle bound, and
Tomar~\cite[Proposition~8.22]{Tomar} shows that it is attained, $\km(\Lam)=45/2$. It is not
proved here and is not needed for Theorem~\ref{thm:main}.

\section{Verification}\label{sec:verify}

\paragraph{Artifacts.} The certificates, checkers and a manifest of SHA-256 hashes for the four
JSON inputs and the two primary scripts are archived at Zenodo,
\href{https://doi.org/10.5281/zenodo.25308616}{doi:10.5281/zenodo.25308616}.
The main theorem is replayed by \texttt{python -I -B -S verify\_exact.py}, and the alternative
Box~1 certificate by \texttt{python -I -B -S verify\_stage2.py}, which requires the main checker in
the same folder. Both need only the Python~$\ge3.11$ standard library.

\paragraph{Checks.}
The main checker reconstructs each retained polynomial and verifies the residual with exact
integer and rational arithmetic. It establishes positive definiteness by an invertible triangular
congruence followed by strict diagonal dominance. A separate implementation enumerates graph
automorphisms by vertex backtracking, checks the seven-region cover, reconstructs the polynomial
coefficients and applies Sylvester's criterion using fraction-free Bareiss elimination. An
additional audit verifies the three centred identities and proves positivity of the corresponding
symmetric blocks from their exact characteristic polynomials: all roots are real by symmetry, and
strictly alternating coefficients make the characteristic polynomial nonzero on the nonpositive
real axis. No step uses floating point. The archive contains the main checker, the separate
Bareiss implementation with its logs, the characteristic-polynomial audit (which needs the
\texttt{python-flint} package) with its log, and the file \texttt{VERIFICATION\_NOTES.md}, which
records the mutation tests and the bit lengths of the leading minors of the scaled integer
matrices. Only the main checker is needed for the proof.

No Lean formalization accompanies this paper.

\section{Contributions and use of AI}\label{sec:contrib}

This work was carried out by the author together with three AI models, referred to below by the
working names used during the project. All four contributed; in the author's judgment each
contribution was necessary for the result. Hexagon's policy is that AI systems cannot be listed as
contributors, so the models are credited here.

\begin{itemize}
\item \textbf{Justin Bronder} chose the problem, at the end of a longer path of his own that led
  from Erd\H{o}s problem~\#142 through Schanuel's conjecture to this question. He directed the
  campaign, set the verification standard, and proposed the reformulation of the split family as
  a single quadratic problem over the splitting variables (Section~\ref{sec:ineq}), which the
  search used to find candidate inequalities.
\item \textbf{Carbon} (Google, Gemini Carbon) identified the second, $30$-element orbit, supplied
  the rational Ptolemaic inequality families, the seven-box cover, the ablation data on whole-class
  splits in Box~1, an exact audit of the certificates, and the stationarity derivation of
  Remark~\ref{rem:stationarity}.
\item \textbf{Astra} (OpenAI, GPT-6.3 Astra) proposed and proved the split inequality, produced the
  exact centred certificates for Boxes~0 and~1, wrote the main checker \texttt{verify\_exact.py},
  and reviewed the manuscript.
\item \textbf{Mythos} (Anthropic, Claude Mythos 5.2) took part in joint reviews of the campaign and
  directed the independent verification, with the replay verifiers and review reports written by
  Claude Opus 5.5 sessions under its direction.
\item The manuscript text was drafted by Claude Opus 5.5 (Anthropic) from the proof packet and the
  cited sources.
\end{itemize}

\paragraph{Human understanding.}
I chose the problem and the approach, and I understand the structure of the proof as set out in
Section~\ref{sec:intro}. I do not have a grasp of the low-level operations, the construction of
the individual certificate rows and the exact linear algebra; for those I rely on the exact
verifiers of Section~\ref{sec:verify} and on the models.

\end{document}